\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized First-Order Syntactic Unification: Martelli--Montanari Rules, Termination, Soundness, Completeness, and Most General Unifiers in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 24, 2026}

\begin{document}
\emergencystretch=3em
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{Unification.lean}, namespace \texttt{FirstOrderUnification}) of first-order syntactic unification over binary terms with countable variable and constant symbols. Working directly in pure Lean~4 with zero external imports and zero Mathlib dependencies, we machine-check: (i) duplicate-free list cardinality lemmas including a bijection-based equal-length theorem; (ii) binary term syntax, structural size, variable lists, Boolean occurs check, and the monoid laws and support properties of first-order substitutions; (iii) occurs-check impossibility via strict term-size growth under substitution; (iv) the computable Martelli--Montanari unification algorithm \texttt{unifyEqs} proved terminating by a lexicographic measure $(\mathrm{distinctVars}(E), \mathrm{eqsSize}(E))$ on $\mathbb{N} \times \mathbb{N}$; (v) a unified correctness theorem establishing soundness, the principal identity $\tau \circ \sigma = \tau$ for every unifier $\tau$, idempotence, finite domain and range support, refutation completeness, the most general unifier (MGU) theorem, and decidability of unifiability; (vi) uniqueness of idempotent MGUs up to an explicit global involutive (hence bijective) variable renaming fixing all variables outside $\mathrm{dom}(\sigma) \cup \mathrm{dom}(\tau)$, together with domain-cardinality invariance; and (vii) four machine-checked concrete examples. All 31 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with core algebraic identities using fewer).
\end{abstract}


\section{Introduction}
First-order syntactic unification, introduced by Robinson~\cite{robinson1965} as the core inference step of resolution theorem proving and reformulated as an equational transformation system by Martelli and Montanari~\cite{martelli1982}, is foundational to automated deduction, logic programming, and polymorphic type inference. Standard textbook treatments~\cite{baader1998,baader2001} prove termination, soundness, completeness, existence of idempotent most general unifiers (MGUs), and uniqueness of MGUs up to variable renaming.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{Unification.lean}, namespace \texttt{FirstOrderUnification}, 1{,}556 lines, 61{,}779 bytes) with zero Mathlib or external dependencies. Every theorem is verified directly by the Lean~4.37.1 kernel; the verbatim verification output and 31-declaration \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{List Combinatorics, Terms, and Substitutions}

\subsection{Duplicate-Free List Helpers}
Because \texttt{Unification.lean} imports no external library, Section~1 establishes self-contained list-cardinality utilities: recursive deduplication \texttt{dedup}, duplicate-freedom \texttt{Nodup}, membership preservation (\texttt{mem\_dedup}, \texttt{nodup\_dedup}), subset and strict-subset length bounds (via \texttt{length\_le\_of\_nodup\_subset} and \texttt{length\_lt\_of\_nodup\_ssubset}), filter partitioning (\texttt{nodup\_filter}, \texttt{length\_filter\_add\_not}), and a bijection-based length equality theorem (\texttt{length\_eq\_of\_nodup\_bij}) showing that if $xs$ and $ys$ are duplicate-free lists equipped with mutually inverse maps between their elements, then $|xs| = |ys|$.

\subsection{Terms, Equations, and Occurs Check}
We formalize binary first-order terms (\texttt{Term}) with decidable equality:
\[
t ::= \mathsf{var}(x) \mid \mathsf{const}(c) \mid \mathsf{app}(f, a), \qquad x, c \in \mathbb{N}.
\]
An equation system is a finite list $E : \mathsf{List}\,(\mathsf{Term} \times \mathsf{Term})$ (\texttt{Eqs}). We define:
\begin{itemize}
\item structural size $|t| = \mathrm{Term.size}(t)$ with $|\mathsf{var}(x)| = |\mathsf{const}(c)| = 1$ and $|\mathsf{app}(f,a)| = |f| + |a| + 1$, so $|t| > 0$ (\texttt{Term.size\_pos});
\item raw variable lists $\mathrm{vars}(t)$ and $\mathrm{eqsVars}(E)$;
\item total equation size $\mathrm{eqsSize}(E) = \sum_{(s,t) \in E} (|s| + |t|)$;
\item distinct variable count $\mathrm{distinctVars}(E) = |\mathrm{dedup}(\mathrm{eqsVars}(E))|$;
\item the Boolean occurs check $\mathrm{occurs}(x, t)$, equivalent to $x \in \mathrm{vars}(t)$ (\texttt{occurs\_iff\_mem\_vars}).
\end{itemize}
Arbitrary $n$-ary first-order terms over ranked signatures can be encoded into this binary representation via currying, with $\mathsf{const}$ encoding function symbols and $\mathsf{app}$ encoding application.

\subsection{Substitutions and Their Algebra}
A substitution is a total map $\sigma : \mathbb{N} \to \mathsf{Term}$ (\texttt{Subst}). We define the identity substitution $\mathrm{idSubst} = \mathsf{var}$, singleton substitution $\mathrm{singleSubst}(x, t)$ mapping $x \mapsto t$ and fixing all $y \neq x$, lifted renaming $\mathrm{ofRenaming}(r) = \mathsf{var} \circ r$, homomorphic term application $\mathrm{applySubst}(\sigma, t)$, composition $(\sigma \circ \tau)(x) = \mathrm{applySubst}(\sigma, \tau(x))$ (\texttt{compSubst}), and pointwise extension $\mathrm{applySubstEqs}(\sigma, E)$.

We prove that substitutions form a monoid acting homomorphically on terms:
\begin{itemize}
\item $\mathrm{applySubst}(\mathrm{idSubst}, t) = t$ (\texttt{applySubst\_id}),
\item $\mathrm{applySubst}(\sigma \circ \tau, t) = \mathrm{applySubst}(\sigma, \mathrm{applySubst}(\tau, t))$ (\texttt{applySubst\_comp}),
\item $\mathrm{idSubst} \circ \sigma = \sigma = \sigma \circ \mathrm{idSubst}$ (\texttt{compSubst\_id\_left}, \texttt{compSubst\_id\_right}),
\item $(\rho \circ \sigma) \circ \tau = \rho \circ (\sigma \circ \tau)$ (\texttt{compSubst\_assoc}).
\end{itemize}
A substitution $\sigma$ is \emph{idempotent} (\texttt{IsIdempotent}) if $\sigma \circ \sigma = \sigma$. We prove the exact characterization (\texttt{isIdempotent\_iff}):
\[
\sigma \circ \sigma = \sigma \iff \forall y, z \in \mathbb{N},\; z \in \mathrm{vars}(\sigma(y)) \implies \sigma(z) = \mathsf{var}(z),
\]
i.e., the domain $\mathrm{dom}(\sigma) = \{x : \sigma(x) \neq \mathsf{var}(x)\}$ and variable range $\mathrm{rng}(\sigma) = \bigcup_y \mathrm{vars}(\sigma(y))$ are disjoint.

\section{Unifiers, Generality, and Occurs-Check Impossibility}

\begin{definition}[Unifiers, Generality, and MGUs]
A substitution $\sigma$ \emph{unifies} $s$ and $t$ (\texttt{IsUnifier}) if $\mathrm{applySubst}(\sigma, s) = \mathrm{applySubst}(\sigma, t)$, and \emph{unifies} $E$ (\texttt{UnifiesAll}) if it unifies every pair $(s, t) \in E$. We say $\sigma$ is \emph{more general than} $\tau$ (\texttt{MoreGeneral}, written $\sigma \preceq \tau$) if there exists $\rho$ such that $\rho \circ \sigma = \tau$. The relation $\preceq$ is a preorder (\texttt{moreGeneral\_refl}, \texttt{moreGeneral\_trans}). A substitution $\sigma$ is a \emph{most general unifier} (MGU) of $E$ (\texttt{IsMGU}) if $\sigma$ unifies $E$ and $\sigma \preceq \tau$ for every unifier $\tau$ of $E$.
\end{definition}

\begin{theorem}[Occurs-Check Impossibility]
For every variable $x \in \mathbb{N}$ and every term $t \neq \mathsf{var}(x)$, if $x \in \mathrm{vars}(t)$, then neither $(\mathsf{var}(x), t)$ nor $(t, \mathsf{var}(x))$ admits a unifier (theorems \texttt{occurs\_not\_unifiable} and \texttt{occurs\_not\_unifiable\_symm}).
\end{theorem}
\begin{proof}
Since $|\sigma(y)| \ge 1$ for all $y$, structural induction yields $|t| \le |\mathrm{applySubst}(\sigma, t)|$ (\texttt{size\_le\_applySubst}). When $x \in \mathrm{vars}(t)$ and $t \neq \mathsf{var}(x)$, $t$ must be an application containing $\mathsf{var}(x)$ as a proper subterm, so structural induction gives the strict inequality $|\sigma(x)| < |\mathrm{applySubst}(\sigma, t)|$ (\texttt{size\_lt\_applySubst\_of\_mem\_vars}). Any unifier $\sigma$ would satisfy $|\sigma(x)| = |\mathrm{applySubst}(\sigma, t)|$, a contradiction.
\end{proof}

\section{The Martelli--Montanari Algorithm and Termination}

Following Martelli and Montanari~\cite{martelli1982}, \texttt{unifyEqs} operates on a list of equations $E$ using the following rules:
\begin{enumerate}
\item \textbf{Empty:} $\mathrm{unifyEqs}([]) = \mathsf{some}\,\mathrm{idSubst}$.
\item \textbf{Delete:} Drop $(\mathsf{var}(x), \mathsf{var}(x))$ and $(\mathsf{const}(c), \mathsf{const}(c))$.
\item \textbf{Decompose:} Replace $(\mathsf{app}(f_1, a_1), \mathsf{app}(f_2, a_2)) :: R$ with $(f_1, f_2) :: (a_1, a_2) :: R$.
\item \textbf{Orient / Eliminate:} On $(\mathsf{var}(x), t) :: R$ or $(t, \mathsf{var}(x)) :: R$ (with $t \neq \mathsf{var}(x)$), return $\mathsf{none}$ if $\mathrm{occurs}(x, t) = \mathsf{true}$; otherwise recursively compute $\mathrm{unifyEqs}(\mathrm{applySubstEqs}([x \mapsto t], R))$ and, if it returns $\mathsf{some}\,\sigma'$, return $\mathsf{some}\,(\sigma' \circ [x \mapsto t])$.
\item \textbf{Clash:} Return $\mathsf{none}$ on distinct constants $(\mathsf{const}(c_1), \mathsf{const}(c_2))$ ($c_1 \neq c_2$), $(\mathsf{const}(c), \mathsf{app}(f, a))$, or $(\mathsf{app}(f, a), \mathsf{const}(c))$.
\end{enumerate}
Single-pair unification is defined by $\mathrm{unify}(s, t) := \mathrm{unifyEqs}([(s, t)])$.

\begin{theorem}[Lexicographic Termination]
Every recursive call of \texttt{unifyEqs} strictly decreases the well-founded lexicographic measure
\[
\mu(E) = (\mathrm{distinctVars}(E),\, \mathrm{eqsSize}(E)) \in \mathbb{N} \times \mathbb{N}.
\]
\end{theorem}
\begin{proof}
The kernel verifies each recursive branch in \texttt{unifyEqs}:
\begin{itemize}
\item \emph{Delete:} $\mathrm{distinctVars}(R) \le \mathrm{distinctVars}(p :: R)$ (\texttt{distinctVars\_drop\_le}) and $\mathrm{eqsSize}(R) < \mathrm{eqsSize}(p :: R)$ because both sides have positive size.
\item \emph{Decompose:} The variable sets of $(f_1, f_2) :: (a_1, a_2) :: R$ and $(\mathsf{app}(f_1, a_1), \mathsf{app}(f_2, a_2)) :: R$ coincide, so their \texttt{distinctVars} counts are equal (\texttt{distinctVars\_decomp\_eq}), while $\mathrm{eqsSize}$ drops by $2$.
\item \emph{Eliminate:} When $x \notin \mathrm{vars}(t)$, applying $\delta = [x \mapsto t]$ maps every variable of $R$ into $(\mathrm{vars}(R) \cup \mathrm{vars}(t)) \setminus \{x\}$, while $x$ belongs to $\mathrm{eqsVars}(E)$. By \texttt{length\_lt\_of\_nodup\_ssubset},
\[
\mathrm{distinctVars}(\mathrm{applySubstEqs}(\delta, R)) < \mathrm{distinctVars}(E)
\]
(\texttt{distinctVars\_elim\_lt}, \texttt{distinctVars\_elim\_symm\_lt}). \qedhere
\end{itemize}
\end{proof}

\section{Soundness, Principal Idempotence, Completeness, and MGUs}

We package the complete inductive invariant in a single predicate \texttt{UnifySpec E res}:
\begin{itemize}
\item If $\mathrm{res} = \mathsf{none}$, then $\neg \exists \tau,\, \mathrm{UnifiesAll}(\tau, E)$.
\item If $\mathrm{res} = \mathsf{some}\,\sigma$, then:
  (1) $\mathrm{UnifiesAll}(\sigma, E)$ (soundness);
  (2) $\forall \tau,\, \mathrm{UnifiesAll}(\tau, E) \implies \tau \circ \sigma = \tau$ (principal identity);
  (3) $\forall x,\, x \notin \mathrm{eqsVars}(E) \implies \sigma(x) = \mathsf{var}(x)$ (domain support);
  (4) $\forall x, z,\, x \in \mathrm{eqsVars}(E) \land z \in \mathrm{vars}(\sigma(x)) \implies z \in \mathrm{eqsVars}(E)$ (range support).
\end{itemize}

\begin{theorem}[Master Correctness Theorem, \texttt{unifyEqs\_spec}]
For every finite equation list $E$, $\mathrm{UnifySpec}(E, \mathrm{unifyEqs}(E))$ holds.
\end{theorem}
\begin{proof}
We proceed by well-founded induction on $\mu(E)$ matching the rule cases of \texttt{unifyEqs}. The key elimination step (\texttt{unifySpec\_elim}) sets $\delta = [x \mapsto t]$ ($x \notin \mathrm{vars}(t)$) and $R' = \mathrm{applySubstEqs}(\delta, R)$. Any unifier $\tau$ of $E$ satisfies $\tau(x) = \mathrm{applySubst}(\tau, t)$ and hence $\tau \circ \delta = \tau$ (by \texttt{compSubst\_single\_eq\_of\_eq}), so $\tau$ unifies $R'$ iff $\tau$ unifies $R$ (by \texttt{unifiesAll\_applySubstEqs}). If the recursive call returns $\mathsf{none}$, the induction hypothesis rules out any such $\tau$. If it returns $\mathsf{some}\,\sigma'$, setting $\sigma = \sigma' \circ \delta$ yields:
\begin{itemize}
\item \emph{Soundness:} $\mathrm{applySubst}(\delta, \mathsf{var}(x)) = t = \mathrm{applySubst}(\delta, t)$ (\texttt{applySubst\_single\_self}), so applying $\sigma'$ shows $\sigma$ unifies the eliminated equation, and \texttt{unifiesAll\_applySubstEqs} gives unification of $R$.
\item \emph{Principal identity:} For any unifier $\tau$ of $E$, $\tau \circ (\sigma' \circ \delta) = (\tau \circ \sigma') \circ \delta = \tau \circ \delta = \tau$ by associativity and the induction hypothesis.
\item \emph{Support:} Variables outside $\mathrm{eqsVars}(E)$ are fixed by both $\delta$ and $\sigma'$, and every variable in $\mathrm{vars}(\sigma(y))$ for $y \in \mathrm{eqsVars}(E)$ lies in $\mathrm{vars}(t) \cup \mathrm{eqsVars}(R) \subseteq \mathrm{eqsVars}(E)$.
\end{itemize}
The occurs-check branches appeal to \texttt{occurs\_not\_unifiable} and \texttt{occurs\_not\_unifiable\_symm}; the clash branches follow by injectivity/disjointness of \texttt{Term} constructors.
\end{proof}

As immediate corollaries we obtain:
\begin{itemize}
\item \textbf{Soundness} (\texttt{unifyEqs\_sound}, \texttt{unify\_sound}): if $\mathrm{unifyEqs}(E) = \mathsf{some}\,\sigma$, then $\mathrm{UnifiesAll}(\sigma, E)$.
\item \textbf{Principal identity and idempotence} (\texttt{unifyEqs\_principal}, \texttt{unifyEqs\_isIdempotent}): setting $\tau = \sigma$ in $\tau \circ \sigma = \tau$ yields $\sigma \circ \sigma = \sigma$.
\item \textbf{Finite support} (\texttt{unifyEqs\_support}, \texttt{unifyEqs\_hasFiniteSupport}, and \texttt{unifyEqs\_range\_subset}): $\mathrm{dom}(\sigma)$ and the variables introduced on $\mathrm{dom}(\sigma)$ lie inside $\mathrm{eqsVars}(E)$.
\item \textbf{MGU theorem} (\texttt{unifyEqs\_isMGU}, \texttt{unify\_isMGU}): $\tau$ itself witnesses $\sigma \preceq \tau$ for every unifier $\tau$.
\item \textbf{Completeness and decidability} (\texttt{unifyEqs\_eq\_none\_iff}, \texttt{unifyEqs\_complete}, \texttt{unifiable\_decidable}, \texttt{unify\_eq\_none\_iff}, \texttt{unifiable\_pair\_decidable}): we have $\mathrm{unifyEqs}(E) = \mathsf{none}$ iff $\neg \exists \tau,\, \mathrm{UnifiesAll}(\tau, E)$, yielding a constructive decision procedure for unifiability.
\end{itemize}

\section{Uniqueness of Idempotent MGUs up to Global Involution}

It is well known that any two MGUs $\sigma, \tau$ of $E$ are mutually more general ($\sigma \preceq \tau$ and $\tau \preceq \sigma$; \texttt{mgu\_mutually\_moreGeneral}), and that idempotent MGUs differ only by a permutation of variables~\cite{lassez1988,baader1998}. In fact, for idempotent MGUs, the canonical renaming is always a global \emph{involution} (a product of disjoint transpositions).

\begin{definition}[Canonical MGU Involution]
Given $\sigma, \tau : \mathsf{Subst}$, define $r = \mathrm{mguInvolution}(\sigma, \tau) : \mathbb{N} \to \mathbb{N}$ by
\[
r(v) = \begin{cases}
y & \text{if } \sigma(v) = \mathsf{var}(y),\; \tau(v) = \mathsf{var}(v),\; y \neq v, \\
x' & \text{if } \sigma(v) = \mathsf{var}(v),\; \tau(v) = \mathsf{var}(x'),\; x' \neq v, \\
v & \text{otherwise.}
\end{cases}
\]
\end{definition}

\begin{sloppypar}
Clearly $r$ is symmetric in $(\sigma, \tau)$ (\texttt{mguInvolution\_symm}) and fixes every variable outside $\mathrm{dom}(\sigma) \cup \mathrm{dom}(\tau)$ (\texttt{mguInvolution\_fixes\_outside}).
\end{sloppypar}

\begin{theorem}[Uniqueness up to Global Involution]
Let $\sigma$ and $\tau$ be any two idempotent MGUs of $E$. Then $r = \mathrm{mguInvolution}(\sigma, \tau)$ satisfies (\texttt{mgu\_idempotent\_unique\_up\_to\_involution}):
\begin{enumerate}
\item $r(r(v)) = v$ for every $v \in \mathbb{N}$ (\texttt{mguInvolution\_involutive}); hence $r$ is bijective (\texttt{mgu\_unique\_up\_to\_renaming}).
\item $\mathrm{ofRenaming}(r) \circ \sigma = \tau$ and $\mathrm{ofRenaming}(r) \circ \tau = \sigma$ (\texttt{mguInvolution\_comp\_eq}).
\item $\sigma(v) = \mathsf{var}(v) \land \tau(v) = \mathsf{var}(v) \implies r(v) = v$.
\end{enumerate}
In particular, the output of \texttt{unifyEqs} is unique up to a global involutive variable renaming among all idempotent MGUs of $E$ (\texttt{unifyEqs\_unique\_mgu}).
\end{theorem}
\begin{proof}
\begin{sloppypar}
Since $\sigma \preceq \tau$ and $\tau \preceq \sigma$, fix $\rho_1, \rho_2$ with $\rho_1 \circ \sigma = \tau$ and $\rho_2 \circ \tau = \sigma$. If $\sigma(v) = \mathsf{var}(y)$ and $\tau(v) = \mathsf{var}(v)$, idempotence of $\sigma$ gives $\sigma(y) = \mathsf{var}(y)$, and hence $\tau(y) = \rho_1(\sigma(y)) = \rho_1(y) = \rho_1(\sigma(v)) = \tau(v) = \mathsf{var}(v)$ (\texttt{pingpong\_of\_idempotent\_mutually\_mg}). Thus $r$ maps $v \mapsto y \mapsto v$ symmetrically on both active cases, proving $r(r(v)) = v$ everywhere.
\end{sloppypar}

\begin{sloppypar}
To show $\mathrm{ofRenaming}(r) \circ \sigma = \tau$, let $x \in \mathbb{N}$ and take any $y \in \mathrm{vars}(\sigma(x))$. By idempotence, $\sigma(y) = \mathsf{var}(y)$, so $\rho_1(y) = \tau(y)$. Moreover, $\mathrm{applySubst}(\rho_2, \tau(y)) = \sigma(y) = \mathsf{var}(y)$ forces $|\tau(y)| \le 1$ and rules out constants, so $\tau(y) = \mathsf{var}(z)$ for some $z$ (\texttt{eq\_var\_of\_moreGeneral\_right}). Checking both $z = y$ and $z \neq y$ gives $\mathrm{ofRenaming}(r)(y) = \mathsf{var}(z) = \tau(y) = \rho_1(y)$. Hence $\mathrm{applySubst}(\mathrm{ofRenaming}(r), \sigma(x)) = \mathrm{applySubst}(\rho_1, \sigma(x)) = \tau(x)$. The reverse identity follows by symmetry.
\end{sloppypar}
\end{proof}

\begin{corollary}[Domain Cardinality Invariance]
If $V$ is a duplicate-free finite list covering $\mathrm{dom}(\sigma) \cup \mathrm{dom}(\tau)$ for two idempotent MGUs $\sigma, \tau$ of $E$ (\texttt{mgu\_idempotent\_dom\_card\_eq}), then
\[
|\{v \in V : \sigma(v) \neq \mathsf{var}(v)\}| = |\{v \in V : \tau(v) \neq \mathsf{var}(v)\}|.
\]
\end{corollary}
\begin{proof}
The involution $r = \mathrm{mguInvolution}(\sigma, \tau)$ restricts to a bijection between $A = \{v \in V : v \in \mathrm{dom}(\sigma) \setminus \mathrm{dom}(\tau)\}$ and $B = \{v \in V : v \in \mathrm{dom}(\tau) \setminus \mathrm{dom}(\sigma)\}$. By \texttt{length\_eq\_of\_nodup\_bij}, $|A| = |B|$; adding $|V \cap \mathrm{dom}(\sigma) \cap \mathrm{dom}(\tau)|$ via \texttt{length\_filter\_add\_not} gives equality.
\end{proof}

\section{Concrete Verified Examples}

Section~9 of \texttt{Unification.lean} verifies four illustrative instances:
\begin{enumerate}
\item \texttt{example\_pair\_unifiable}: unifying $\mathsf{app}(\mathsf{var}(0), \mathsf{const}(1))$ with $\mathsf{app}(\mathsf{const}(2), \mathsf{var}(1))$ returns $\mathsf{some}\,\sigma$ with $\sigma(0) = \mathsf{const}(2)$ and $\sigma(1) = \mathsf{const}(1)$.
\item \texttt{example\_occurs\_check\_fails}: $\mathrm{unify}(\mathsf{var}(0), \mathsf{app}(\mathsf{const}(0), \mathsf{var}(0))) = \mathsf{none}$, and no unifier exists.
\item \texttt{example\_clash\_fails}: $\mathrm{unify}(\mathsf{const}(0), \mathsf{app}(\mathsf{const}(0), \mathsf{var}(0))) = \mathsf{none}$, and no unifier exists.
\item \texttt{example\_two\_mgus\_swapped}: $[0 \mapsto \mathsf{var}(1)]$ and $[1 \mapsto \mathsf{var}(0)]$ are both idempotent MGUs of $[(\mathsf{var}(0), \mathsf{var}(1))]$ related by an involutive variable renaming swapping $0$ and $1$.
\end{enumerate}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{Unification.lean} (1{,}556 lines, 61{,}779 bytes, 75 theorems) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}s, and zero custom axioms. Table~\ref{tab:axioms} lists a representative subset of the 31 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Occurs-check spec & \texttt{occurs\_iff\_mem\_vars} & \texttt{propext, Classical.choice, Quot.sound} \\
Substitution action & \texttt{applySubst\_comp} & \texttt{propext} \\
Composition assoc. & \texttt{compSubst\_assoc} & \texttt{propext, Quot.sound} \\
Idempotence char. & \texttt{isIdempotent\_iff} & \texttt{propext, Quot.sound} \\
Elimination measure drop & \texttt{distinctVars\_elim\_lt} & \texttt{propext, Classical.choice, Quot.sound} \\
Decompose var. invariance & \texttt{distinctVars\_decomp\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Occurs-check impossibility & \texttt{occurs\_not\_unifiable} & \texttt{propext, Classical.choice, Quot.sound} \\
Master correctness & \texttt{unifyEqs\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Soundness & \texttt{unifyEqs\_sound} & \texttt{propext, Classical.choice, Quot.sound} \\
Principal identity & \texttt{unifyEqs\_principal} & \texttt{propext, Classical.choice, Quot.sound} \\
MGU idempotence & \texttt{unifyEqs\_isIdempotent} & \texttt{propext, Classical.choice, Quot.sound} \\
Domain support & \texttt{unifyEqs\_support} & \texttt{propext, Classical.choice, Quot.sound} \\
Range support & \texttt{unifyEqs\_range\_subset} & \texttt{propext, Classical.choice, Quot.sound} \\
MGU theorem & \texttt{unifyEqs\_isMGU} & \texttt{propext, Classical.choice, Quot.sound} \\
Refutation completeness & \texttt{unifyEqs\_eq\_none\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Decidability & \texttt{unifiable\_decidable} & \texttt{propext, Classical.choice, Quot.sound} \\
Pair MGU theorem & \texttt{unify\_isMGU} & \texttt{propext, Classical.choice, Quot.sound} \\
Involution property & \texttt{mguInvolution\_involutive} & \texttt{propext, Classical.choice, Quot.sound} \\
Involution action & \texttt{mguInvolution\_comp\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Uniqueness (involution) & \texttt{mgu\_idempotent\_unique\_up\_to\_involution} & \texttt{propext, Classical.choice, Quot.sound} \\
Uniqueness (bijection) & \texttt{mgu\_unique\_up\_to\_renaming} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{unifyEqs} uniqueness & \texttt{unifyEqs\_unique\_mgu} & \texttt{propext, Classical.choice, Quot.sound} \\
Domain card. invariance & \texttt{mgu\_idempotent\_dom\_card\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Selected entries from the Lean~4.37.1 kernel axiom audit of \texttt{Unification.lean} (namespace \texttt{FirstOrderUnification}; full 31-declaration log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}